\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Counting cuts of the cubic lattice with spanning trees},pdfauthor={Yan Ru Pei},pdfkeywords={minimal cuts, Peierls contours, uniform spanning tree, spanning-tree entropy, lattice slopes, Potts model}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathbb F}
\newcommand{\M}{\mathcal M}
\newcommand{\mm}{\mathfrak m}
\newcommand{\Pp}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\p}{\mathfrak p}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\pin}{67a4a8f28e761fb657f3f7db5b1ffdc205571d4e}
\newcommand{\pinshort}{67a4a8f}
\newcommand{\paperdoi}{10.5281/zenodo.25537665}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Counting cuts of the cubic lattice\\with spanning trees}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 22, 2026\\[4pt]\small\href{https://doi.org/\paperdoi}{\texttt{https://doi.org/\paperdoi}}}
\begin{document}
\maketitle

\begin{abstract}
Let \(h_d\) be the spanning-tree entropy per site of \(\Z^d\), \(d\ge2\). We show that at most \(d^{-1}e^{(m-1)h_d/(d-1)}\) minimal cuts of \(\Z^d\) have \(m\) edges and contain a given edge. This is less than \((2d)^{m/(d-1)}\), whose exponent for large \(d\) is about half that of the bound of Balister and Bollob\'as. The growth rate per edge is at most \(2.309\) on \(\Z^3\) and \(1.948\) on \(\Z^4\). We also show that a finite connected subgraph of \(\Z^d\) with \(b\) independent cycles has at least \(e^{b\,h_d/(d-1)}\) spanning trees, with the best possible constant. For planar regions without holes this is a theorem of Tapp. Both results follow from one lower bound for the probability that a uniform spanning tree avoids a given set of edges. We prove it by treating edges as vectors in a module over Laurent polynomials and bounding the covolumes of its submodules. As an application, the transition of the \(q\)-state Potts model is discontinuous for all integers \(q\ge157\) in three dimensions and \(q\ge222\) in four.
\end{abstract}

\section{Introduction}

A \emph{cut} of \(\Z^d\) is the set of all edges between \(A\) and \(A^c\), where \(A\) and \(A^c\) are nonempty and each induces a connected subgraph of the nearest-neighbor graph. The finite cuts are the minimal finite edge sets whose removal disconnects \(\Z^d\). They are the primitive contours of the Peierls argument, which needs a bound on the number of cuts with \(m\) edges through a given edge. We bound this number by the entropy of spanning trees.

Write \(\tau(G)\) for the number of spanning trees of a finite connected graph \(G\), and \(b(G)=|E(G)|-|V(G)|+1\) for its number of independent cycles. For \(d\ge2\) put
\[
 h_d=\int_{[0,1]^d}\log\Bigl(2d-2\sum_{i=1}^d\cos2\pi x_i\Bigr)\,dx,\qquad \kappa_d=\frac{h_d}{d-1}.
\]
A cube with \(N\) sites has \(e^{h_dN+o(N)}\) spanning trees and about \((d-1)N\) independent cycles, so \(\kappa_d\) is the entropy per cycle. We have \(\log d\le h_d<\log2d\), by \eqref{eq:amgm} below and Jensen's inequality.

\begin{theorem}\label{thm:cuts}
Let \(d\ge2\), let \(e\) be an edge of \(\Z^d\) and let \(N_m\) be the number of finite cuts with \(m\) edges that contain \(e\). Then
\[
 \sum_m N_m\,e^{-\kappa_d(m-1)}\le\frac1d .
\]
In particular \(N_m\le d^{-1}e^{\kappa_d(m-1)}<(2d)^{m/(d-1)}\).
\end{theorem}

\begin{theorem}\label{thm:trees}
Let \(d\ge2\). Every finite connected subgraph \(H\) of \(\Z^d\) satisfies \(\tau(H)\ge e^{\kappa_d b(H)}\). No larger constant than \(\kappa_d\) has this property.
\end{theorem}

Both theorems come from an estimate for the uniform spanning tree \(T\) of the torus \(G_L=(\Z/L\Z)^d\). A finite set \(I\) of edges of \(\Z^d\) is also a set of edges of \(G_L\) when \(L\) is large.

\begin{proposition}\label{prop:avoid}
Let \(d\ge2\) and let \(I\) be a finite set of edges such that \(\Z^d\setminus I\) is connected. Then \(\lim_{L\to\infty}\Pp_{G_L}(T\cap I=\emptyset)\) exists and is at least \(e^{-\kappa_d|I|}\).
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:cuts} from Proposition~\ref{prop:avoid}]
Let \(\mathcal E\) be a finite set of finite cuts containing \(e\). For large \(L\) they are cuts of \(G_L\). If \(T\cap E=\{e\}\) for some \(E\in\mathcal E\), then \(T\setminus e\) consists of spanning trees of the two sides of \(E\). So \(T\) and \(e\) determine \(E\), and the events \(\{T\cap E=\{e\}\}\), \(E\in\mathcal E\), are disjoint. They are contained in \(\{e\in T\}\), which has probability \((L^d-1)/(dL^d)\) by symmetry. Since \(T\) meets every cut,
\[
 \Pp_{G_L}(T\cap E=\{e\})=\Pp_{G_L}\bigl(T\cap(E\setminus e)=\emptyset\bigr).
\]
The graph \(\Z^d\setminus(E\setminus e)\) is connected, so by Proposition~\ref{prop:avoid} the limit of this probability is at least \(e^{-\kappa_d(|E|-1)}\). Sum over \(\mathcal E\), let \(L\to\infty\), and then let \(\mathcal E\) grow. The last inequality of the theorem holds because \(\kappa_d<\log(2d)/(d-1)\).
\end{proof}

Theorem~\ref{thm:trees} is deduced in Section~\ref{sec:trees} by cutting a large cube into copies of a box around \(H\).

\paragraph{Earlier bounds on cuts.}
Ruelle's argument gives a growth rate of at most \(3\) per edge in every dimension (see \cite{LM,Bonati}). Lebowitz and Mazel \cite[Corollary~1.2 and Lemma~1.3]{LM} found the correct order \((\log d)/d\) of the exponent for large \(d\). Balister and Bollob\'as \cite[Theorems~6 and~7]{BB} proved that the number of cuts with \(m\) edges around a given site lies between \((C_1d)^{m/2d}\) and \((8d)^{2m/d}\) for large even \(m\). They bound the number of cuts through a given edge by \((8d^2)^{-1}(8e^2d^2)^{m/d}\). Keeping the exact radius of convergence of their generating function and optimizing its free parameter (compare \cite{XT}) improves the constants but not the leading order \(2(\log d)/d\) of the exponent. Theorem~\ref{thm:cuts} replaces this by \((\log d)/d\), which leaves a factor of two to the lower bound. The rates per edge are as follows, rounded up. The second row uses this improvement of \cite{BB}, with the parameter chosen numerically.
\[
\begin{array}{l|rrrrrrr}
 d&3&4&5&6&8&10&20\\ \hline
 \text{Ruelle}&3&3&3&3&3&3&3\\
 \text{\cite{BB}, optimized}&6.59&4.98&4.03&3.43&2.74&2.35&1.65\\
 e^{\kappa_d}&2.309&1.948&1.752&1.628&1.479&1.391&1.214
\end{array}
\]
In three dimensions an exploration of the cut gives \(1000/427<2.342\) \cite[Lemma~5.1]{Pei}, so there the improvement is small. In the plane our bound is of no use. Finite cuts of \(\Z^2\) are dual polygons, whose growth rate is trivially at most \(3\), while \(e^{\kappa_2}=e^{h_2}\approx3.21\). On general graphs, Easo, Severo and Tassion \cite{EST} proved that the number of cuts of size \(m\) around a vertex grows at most exponentially in \(m\) whenever the critical parameter of uniform percolation is below one.

\paragraph{Earlier bounds on trees.}
Suppose that \(H\subset\Z^2\) consists of the vertices and edges on and inside a closed loop. Then \(b(H)\) is the enclosed area, and Theorem~\ref{thm:trees} is the lower bound of Tapp \cite[Theorem~1.4]{Tapp}. His Theorem~5.1 covers every finite connected \(H\subset\Z^2\), with \(b(H)\) replaced by the number of unit squares contained in \(H\), which is at most \(b(H)\). He adds one vertex at a time and compares random walks on the graph with those in a half-plane. In dimension \(d\ge3\) a vertex can close up to \(d-1\) cycles at once, and a vertex that closes fewer has to be compared with the average \(\kappa_d\). We did not find a proof along these lines. For graphs of maximal degree \(D\), Robson \cite{Robson} asks for the largest \(\beta\) with \(\tau(G)\ge\beta^{b(G)}\). He conjectures \(\beta=(D+1)^{2/D}\) and proves this for \(D=3\). Theorem~\ref{thm:trees} answers the analogous question for subgraphs of \(\Z^d\).

\paragraph{Idea of the proof.}
By the transfer-current theorem \cite{BP}, \(\Pp(T\cap I=\emptyset)\) is the squared volume of the parallelepiped spanned by the edges in \(I\) after projecting away from the stars of all vertices. We repeat \(I\) periodically with period \(n\) in each direction, which costs nothing by negative correlations. The volume per period then becomes an average over characters. The projected edges generate a module over the Laurent polynomials with integer coefficients, and each submodule has a covolume. As for lattices in Euclidean space \cite{Stuhler,Grayson}, the logarithm of the covolume is submodular. The bound we want says that no submodule \(U\) has slope, that is log covolume per dimension, below \(-\kappa_d\). By submodularity it is enough to check submodules invariant under all translations and all permutations of the coordinates (Section~\ref{sec:slope}). These are subspaces over the full field of rational functions in \(d\) variables, and all their Pl\"ucker coordinates are nonzero by symmetry. The inequality between arithmetic and geometric means finishes the proof, because an integer polynomial has nonnegative Mahler measure.

\paragraph{The Potts model.}
Give a configuration of \(q\) colors on a finite subset of \(\Z^d\) the weight \(\exp(\beta\sum\1_{\{\sigma_x=\sigma_y\}})\), summed over nearest-neighbor edges. For \(p=1-e^{-\beta}\) let \(\phi^0_p\), \(\phi^1_p\) be the free and wired random-cluster measures on \(\Z^d\) with cluster weight \(q\). Put \(\theta(p)=\phi^1_p(0\leftrightarrow\infty)\), \(p_c=\inf\{p:\theta(p)>0\}\) and \(\beta_c=-\log(1-p_c)\). Let \(\mathcal P(\beta)\) be the pressure, the limit of the logarithm of the partition function per site, and \(D_r\) the event that \(0\) is connected to graph distance \(r\).

\begin{theorem}\label{thm:potts}
Let \(d=3\) and \(q\ge157\), or \(d=4\) and \(q\ge222\). Then
\[
 \theta(p_c)\ge10^{-3},\qquad\sum_{x\in\Z^d}\phi^0_{p_c}(0\leftrightarrow x)<\infty,\qquad\mathcal P'_+(\beta_c)>\mathcal P'_-(\beta_c),
\]
and \(\phi^0_{p_c}(D_r)\le Ce^{-cr}\) for all \(r\ge1\), with \(C,c>0\) depending on \(d,q\).
\end{theorem}

Duminil-Copin \cite[Conjecture~2]{DC} asks for a discontinuous transition for all integers \(d,q\ge3\). In \cite{Pei} we proved the conclusions of Theorem~\ref{thm:potts} for all pairs except \(803\), with the ranges \(q\ge170\) for \(d=3\) and \(q\ge393\) for \(d=4\). Now \(619\) pairs remain, among them \(d=q=3\). For \(d\ge5\) the argument of Section~\ref{sec:potts} gives nothing beyond \cite{Pei}. Section~\ref{sec:infinite} proves a version of Theorem~\ref{thm:cuts} for infinite cuts, which the application needs.

\section{Trees in subgraphs}\label{sec:trees}

\begin{proof}[Proof of Theorem~\ref{thm:trees} from Proposition~\ref{prop:avoid}]
Let \(H\) be contained in a box of side \(n\). Divide a box \(B\) of side \(kn\) into \(k^d\) boxes of side \(n\), each containing one translate of \(H\). Contracting each translate to a point leaves a connected graph. Let \(F\) be the edge set of one of its spanning trees, and let \(H'\) be the union of the translates and \(F\), a connected spanning subgraph of \(B\). Every cycle of \(H'\) lies in one translate, so \(\tau(H')=\tau(H)^{k^d}\) and \(b(H')=k^db(H)\).

Let \(I\) consist of the edges of \(B\) outside \(H'\) and of all edges leaving \(B\) except one. Then \(\Z^d\setminus I\) is connected. A spanning tree of \(G_L\) avoiding \(I\) consists of a spanning tree of \(H'\), one of \(G_L\setminus B\), and the remaining edge. Joining spanning trees of \(B\) and of \(G_L\setminus B\) by that edge shows \(\tau(G_L)\ge\tau(B)\tau(G_L\setminus B)\). Hence \(\Pp_{G_L}(T\cap I=\emptyset)\le\tau(H')/\tau(B)\), and Proposition~\ref{prop:avoid} gives
\[
 \tau(H')\ge e^{-\kappa_d|I|}\,\tau(B).
\]
Here \(|I|\le|E(B)|-(|B|-1)-k^db(H)+2d(kn)^{d-1}\), with \(|B|=(kn)^d\) and \(|E(B)|\le d|B|\). The nonzero eigenvalues of the Laplacian of \(B\) are \(2d-2\sum_i\cos(\pi j_i/(kn))\) with \(0\le j_i<kn\), not all zero, so \(\log\tau(B)=h_d|B|+o(|B|)\) as \(k\to\infty\) by the matrix-tree theorem. Since \(h_d=(d-1)\kappa_d\),
\[
 k^d\log\tau(H)\ge h_d|B|-\kappa_d(d-1)|B|+\kappa_dk^db(H)-o(k^d)=\kappa_dk^db(H)-o(k^d).
\]
Divide by \(k^d\) and let \(k\to\infty\). The constant is optimal because \(\log\tau(B)/b(B)\to h_d/(d-1)\).
\end{proof}

\section{Edges modulo stars}\label{sec:module}

\paragraph{Integer polynomials.}
Let \(\T\) be the unit circle and integrate over \(\T^d\) with respect to Haar measure. For a nonzero Laurent polynomial \(P\) with integer coefficients let \(\mm(P)=\int\log|P|\) be its logarithmic Mahler measure. Applying Jensen's formula in one variable at a time, until a nonzero integer coefficient is reached, gives \(\mm(P)\ge0\) and the integrability of \(\log|P|\). If \(P_1,\dots,P_N\) are nonzero integer Laurent polynomials, the inequality between arithmetic and geometric means gives
\begin{equation}\label{eq:amgm}
 \int\log\sum_{k=1}^N|P_k|^2\ge\log N+\frac1N\sum_{k=1}^N2\mm(P_k)\ge\log N .
\end{equation}

\paragraph{The module.}
Let \(R=\Z[z_1^{\pm1},\dots,z_d^{\pm1}]\), a unique factorization domain whose units are \(\pm\) monomials, and let \(\F\) be its field of fractions. Finite integer combinations of oriented edges of \(\Z^d\) form the free module \(R^d\). Its basis vector \(e_i\) is the edge from \(0\) to the \(i\)th unit vector, and \(z^a\) translates by \(a\). The star of the origin is
\[
 g=\sum_{i=1}^dg_ie_i,\qquad g_i=z_i^{-1}-1,
\]
and \(|g(z)|^2=2d-2\sum_i\operatorname{Re}z_i\), so \(\int\log|g|^2=h_d\). By \eqref{eq:amgm}, \(h_d\ge\log d\). We study
\[
 \M=R^d/Rg .
\]
It is torsion-free. If \(rv=sg\) with \(r\ne0\), then \(r\) divides \(s\) since \(g_1\) and \(g_2\) are coprime, and \(v\in Rg\).

Fix \(n\ge1\). Let \(\Gamma=(n\Z)^d\), \(R_n=\Z[\Gamma]\subset R\) and \(\F_n\) the field of fractions of \(R_n\). The ring \(R\) is free over \(R_n\) with basis \(z^a\), \(a\in\{0,\dots,n-1\}^d=:\mathcal D\). So \(\M\) is a finitely generated torsion-free \(R_n\)-module, contained in
\[
 W=\M\otimes_{R_n}\F_n=\F^d/\F g,\qquad\dim_{\F_n}W=(d-1)n^d .
\]

\paragraph{Volumes.}
For \(z\in\T^d\) with \(g(z)\ne0\) and \(u,v\in\M\) let \(\ang{u,v}_z\) be the inner product in \(\C^d\) of the projections of \(u(z)\) and \(v(z)\) orthogonal to \(g(z)\). A point \(\vartheta\in\T^d\) is a character of \(\Gamma\), and we write \(z^n=\vartheta\) if \(z_i^n=\vartheta_i\) for all \(i\). Put
\[
 \ang{u,v}_\vartheta=n^{-d}\sum_{z^n=\vartheta}\ang{u,v}_z,\qquad
 \norm{u_1\wedge\dots\wedge u_r}_\vartheta^2=\det\bigl(\ang{u_i,u_k}_\vartheta\bigr)_{i,k}.
\]
With this normalization the change from the vectors \(z^a\), \(a\in\mathcal D\), to the points of \(\{z^n=\vartheta\}\) is unitary. The norm extends to decomposable vectors \(\omega\) in the exterior powers of \(W\) over \(\F_n\), with \(\norm{c\,\omega}_\vartheta=|c(\vartheta)|\norm{\omega}_\vartheta\) for \(c\in\F_n\).

Let \(\mathcal S=\bigwedge_{a\in\mathcal D}z^ag\). The formula for a Gram determinant after projecting orthogonally to a subspace gives, for any lifts \(\tilde u_i\in R^d\) of \(u_i\),
\begin{equation}\label{eq:gram}
 \norm{u_1\wedge\dots\wedge u_r}^2_\vartheta=\frac{|\tilde u_1\wedge\dots\wedge\tilde u_r\wedge\mathcal S|^2_\vartheta}{|\mathcal S|^2_\vartheta},\qquad|\mathcal S|^2_\vartheta=\prod_{z^n=\vartheta}|g(z)|^2 ,
\end{equation}
where \(|\cdot|_\vartheta\) is the Euclidean norm of the coefficient vector over \(R_n\) in the basis \(z^ae_i\), evaluated at \(\vartheta\). The integral of \(\log|\mathcal S|^2_\vartheta\) is \(n^dh_d\).

\paragraph{Covolumes.}
For an \(\F_n\)-subspace \(U\subset W\) of dimension \(r\) let \(\M_U=\M\cap U\), a finitely generated \(R_n\)-module of rank \(r\). The image of \(\bigwedge^r\M_U\) in the line \(\bigwedge^rU\) is a nonzero finitely generated \(R_n\)-module. Since \(R_n\) is a unique factorization domain, this image is \(J_U\omega_U\) for an ideal \(J_U\subset R_n\) whose elements have greatest common divisor \(1\), and a vector \(\omega_U\) that is unique up to units. Define
\[
 \lambda(U)=\int\log\norm{\omega_U}^2_\vartheta\,d\vartheta,\qquad\lambda(0)=0 .
\]

\begin{lemma}\label{lem:cov}
\begin{enumerate}
\item If \(u_1,\dots,u_r\in\M\) form an \(\F_n\)-basis of \(U\), then \(\int\log\norm{u_1\wedge\dots\wedge u_r}^2_\vartheta\,d\vartheta\ge\lambda(U)\).
\item \(\lambda(U)\) is finite and at least \(-n^dh_d\).
\item \(\lambda(U_1+U_2)+\lambda(U_1\cap U_2)\le\lambda(U_1)+\lambda(U_2)\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We have \(u_1\wedge\dots\wedge u_r=c\,\omega_U\) with \(0\ne c\in R_n\), and \(\mm(c)\ge0\).

(ii) Each coefficient \(x\in\F_n\) of \(\omega_U\wedge\mathcal S\) satisfies \(J_Ux\subset R_n\). Since the elements of \(J_U\) are coprime, \(x\in R_n\). The vector is not zero, so one of its coefficients already gives \(\int\log|\omega_U\wedge\mathcal S|^2_\vartheta\ge0\), and the integral is finite. Now use \eqref{eq:gram}.

(iii) Put \(U_0=U_1\cap U_2\) and \(U_3=U_1+U_2\), and write \(\omega_i=\omega_{U_i}\). Let \(a\) be a basis of \(U_0\), and let \((a,b)\) and \((a,c)\) be bases of \(U_1\) and \(U_2\). We use the same letters for the exterior products of these bases. The rule
\[
 (a\wedge b)\otimes(a\wedge c)\longmapsto(a\wedge b\wedge c)\otimes a
\]
defines an isomorphism from \(\det U_1\otimes\det U_2\) to \(\det U_3\otimes\det U_0\) that does not depend on the bases, since both sides scale in the same way when \(a\), \(b\) or \(c\) is changed, also by adding vectors of \(U_0\) to \(b\) or \(c\). Let it map \(\omega_1\otimes\omega_2\) to \(\mu\,\omega_3\otimes\omega_0\) with \(\mu\in\F_n\), \(\mu\ne0\).

We claim that \(\mu\in R_n\). An element of \(\F_n\) lies in the unique factorization domain \(R_n\) if it lies in the localization at every prime \(\p\) of height one. These localizations are discrete valuation rings. There \(J_U\) becomes the unit ideal and \((\M_U)_\p\) is free, so \(\omega_U\) generates its top exterior power. The module \((\M_{U_0})_\p=(\M_{U_i})_\p\cap U_0\) is saturated in \((\M_{U_i})_\p\) for \(i=1,2\), hence a direct summand. Choose a basis \(a\) of it and extend it to bases \((a,b)\) and \((a,c)\) of the two modules. Up to units, \(\omega_0=a\), \(\omega_1=a\wedge b\) and \(\omega_2=a\wedge c\). Since \(a,b,c\) lie in \((\M_{U_3})_\p\), the vector \(a\wedge b\wedge c\) is a multiple of \(\omega_3\) over the local ring, so \(\mu\) lies in it.

For almost every \(\vartheta\) we have \(\norm{a\wedge b\wedge c}\norm a\le\norm{a\wedge b}\norm{a\wedge c}\). To see this divide by \(\norm a^2\), project orthogonally to the span of \(a\), and use \(\norm{b'\wedge c'}\le\norm{b'}\norm{c'}\). Hence \(|\mu(\vartheta)|\norm{\omega_3}_\vartheta\norm{\omega_0}_\vartheta\le\norm{\omega_1}_\vartheta\norm{\omega_2}_\vartheta\). Take logarithms, integrate, and use \(\mm(\mu)\ge0\).
\end{proof}

\paragraph{Symmetry.}
The translations \(z_i\) act on \(W\) linearly over \(\F_n\) and preserve \(\M\) and each form \(\ang{\cdot,\cdot}_\vartheta\). A permutation \(\pi\) of the coordinates acts by \(z_i\mapsto z_{\pi(i)}\), \(e_i\mapsto e_{\pi(i)}\). It fixes \(g\), maps \(\M\) to itself, acts on \(W\) semilinearly over \(\F_n\), and permutes the characters \(\vartheta\) in a measure-preserving way. So \(\lambda(\sigma U)=\lambda(U)\) for all \(\sigma\) in the group generated by translations and permutations. Translations in \(\Gamma\) act by scalars, so this group acts on the set of subspaces of \(W\) through a finite quotient \(\Sigma\).

\section{The slope inequality}\label{sec:slope}

\begin{proposition}\label{prop:slope}
Every \(\F_n\)-subspace \(U\subset W\) satisfies \(\lambda(U)+\kappa_d\dim_{\F_n}U\ge0\).
\end{proposition}

We first treat the subspaces that are invariant under \(\Sigma\).

\begin{lemma}\label{lem:invariant}
The inequality of Proposition~\ref{prop:slope} holds for every \(\Sigma\)-invariant subspace \(V\).
\end{lemma}

\begin{proof}
An invariant \(V\) is stable under \(R\), and \(\F=R\otimes_{R_n}\F_n\). So \(V\) is an \(\F\)-subspace of \(\F^d/\F g\). Let \(j=\dim_\F V\in\{0,\dots,d-1\}\), so that \(\dim_{\F_n}V=jn^d\). The line \((\bigwedge^j_\F V)\wedge g\) in \(\bigwedge^{j+1}\F^d\) contains a vector \(w\in\bigwedge^{j+1}R^d\) with coprime coefficients, unique up to units of \(R\), and its intersection with \(\bigwedge^{j+1}R^d\) is \(Rw\).

\emph{Step 1. We have \(\lambda(V)\ge n^d\bigl(\int\log|w|^2-h_d\bigr)\).} Choose an \(\F\)-basis \(v_1,\dots,v_j\in\M_V\) of \(V\), denote lifts to \(R^d\) by the same letters, and write \(v_1\wedge\dots\wedge v_j\wedge g=c'w\) with \(c'\in R\). The vectors \(z^av_i\), \(a\in\mathcal D\), \(1\le i\le j\), form an \(\F_n\)-basis of \(V\). By the unitary change of basis above,
\[
 \log\Bigl\lVert\bigwedge_{a,i}z^av_i\Bigr\rVert^2_\vartheta=\sum_{z^n=\vartheta}\log\frac{|v_1\wedge\dots\wedge v_j\wedge g|^2(z)}{|g(z)|^2},
\]
and the integral of this over \(\vartheta\) is \(n^d\bigl(2\mm(c')+\int\log|w|^2-h_d\bigr)\). Write \(\bigwedge_{a,i}z^av_i=c\,\omega_V\) with \(c\in R_n\). Then \(\lambda(V)\) is this integral minus \(2\mm(c)\), so it is enough to show \(\mm(c)\le n^d\mm(c')\). Let \(\Nm\) be the norm from \(R\) to \(R_n\). Since \(\Nm(c')(\vartheta)=\prod_{z^n=\vartheta}c'(z)\), we have \(\mm(\Nm(c'))=n^d\mm(c')\), and it is enough that \(c\) divides \(\Nm(c')\).

Localize at a prime \(\p\) of \(R_n\) of height one. The ring \(R_\p=R\otimes_{R_n}(R_n)_\p\) is a normal domain and finite over a discrete valuation ring. So it is a semilocal Dedekind domain, hence a principal ideal domain, and the finitely generated torsion-free module \((\M_V)_\p\) is free over it, with a basis \(y_1,\dots,y_j\). Write \(v_i=\sum_kB_{ik}y_k\) with a matrix \(B\) over \(R_\p\). Over \((R_n)_\p\) the vectors \(z^ay_i\) form a basis of \((\M_V)_\p\), so \(c=\Nm(\det B)\) up to a unit. On the other hand \(y_1\wedge\dots\wedge y_j\wedge g\) lies in \(\bigwedge^{j+1}R_\p^d\cap\F w=R_\p w\), because the coefficients of \(w\) are coprime. So \(c'=\det B\cdot c''\) with \(c''\in R_\p\), and \(\Nm(c')=\Nm(\det B)\Nm(c'')\) is a multiple of \(c\) in \((R_n)_\p\). This holds for every \(\p\), so \(c\) divides \(\Nm(c')\) in \(R_n\).

\emph{Step 2. We have \(\int\log|w|^2\ge\bigl(1-\frac j{d-1}\bigr)h_d\).} If \(j=0\), then \(w=g\) up to a unit and equality holds. If \(j=d-1\), then \(w\) has a single coefficient, which is a unit, and both sides vanish. Let \(1\le j\le d-2\), so \(d\ge3\). Since \(V\) and \(g\) are invariant under permutations \(\pi\) of the coordinates, \(\pi w\) is a unit times \(w\). So the coefficient of \(w\) at one set of \(j+1\) indices vanishes exactly when the coefficient at any other such set does. As \(w\ne0\), all \(\binom d{j+1}\) coefficients are nonzero, and \eqref{eq:amgm} gives
\[
 \int\log|w|^2\ge\log\binom d{j+1}.
\]
We compare this with \(\bigl(1-\frac j{d-1}\bigr)h_d\), where \(h_d<\log2d\). If \(j=d-2\), then \(\binom d{j+1}=d\), and \(h_d/(d-1)<\frac12\log2d\le\log d\). If \(1\le j\le d-3\), then \(d\ge4\) and \(\binom d{j+1}\ge\binom d2\). For \(d\ge5\) this is at least \(2d\). For \(d=4\) and \(j=1\) it is \(6\), and \(\log6>\frac23\log8=\log4\).

The two steps give \(\lambda(V)\ge-n^d\frac j{d-1}h_d=-\kappa_d\dim_{\F_n}V\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:slope}]
Let \(\Phi(U)=\lambda(U)+\kappa_d\dim_{\F_n}U\). By Lemma~\ref{lem:cov}, \(\Phi\) is submodular and \(\inf\Phi\) is finite. Let \(\varepsilon>0\) and choose \(U\) with \(\Phi(U)\le\inf\Phi+\varepsilon\). List \(\Sigma=\{\sigma_1,\dots,\sigma_s\}\) and put \(V_1=\sigma_1U\), \(V_{i+1}=V_i+\sigma_{i+1}U\). Submodularity gives
\[
 \Phi(V_{i+1})\le\Phi(V_i)+\Phi(\sigma_{i+1}U)-\Phi(V_i\cap\sigma_{i+1}U)\le\Phi(V_i)+\varepsilon .
\]
So \(\Phi(V_s)\le\inf\Phi+s\varepsilon\). The space \(V_s\) is invariant, hence \(\Phi(V_s)\ge0\) by Lemma~\ref{lem:invariant}. Let \(\varepsilon\to0\) with \(s\) fixed.
\end{proof}

\section{Avoiding a set of edges}\label{sec:avoid}

\begin{proof}[Proof of Proposition~\ref{prop:avoid}]
For a finite connected graph let \(Y\) be the orthogonal projection of its edge space onto the span of the stars. The transfer-current theorem \cite{BP} gives
\[
 \Pp(T\cap I=\emptyset)=\det\bigl((1-Y)_{I\times I}\bigr).
\]
On \(G_L\) the entry of \(Y\) for the edges \(z^ae_i\) and \(z^be_j\) is, up to conjugation,
\[
 L^{-d}\sum_{z^L=1,\,z\ne1}z^{a-b}\,\frac{g_i(z)\overline{g_j(z)}}{|g(z)|^2}.
\]
This is a Riemann sum of a bounded function that is continuous away from \(z=1\). So for fixed \(I\) the probability converges as \(L\to\infty\), and we may take the limit along \(L=kn\), \(k\to\infty\), with a fixed \(n\). Fischer's inequality gives, for disjoint \(I_1\) and \(I_2\),
\begin{equation}\label{eq:fischer}
 \Pp\bigl(T\cap(I_1\cup I_2)=\emptyset\bigr)\le\Pp(T\cap I_1=\emptyset)\,\Pp(T\cap I_2=\emptyset).
\end{equation}

\paragraph{Periodic sets.}
Choose \(n\) so large that a box of side \(n\) contains \(I\) at distance at least \(2\) from its boundary. Let \(I_{\mathrm{per}}=\bigcup_{\gamma\in\Gamma}(I+\gamma)\) and \(H=\Z^d\setminus I_{\mathrm{per}}\). The graph \(H\) is connected. From any vertex of a box we can follow a path in \(\Z^d\setminus I\) until it reaches the boundary layer of the box, and the boundary layers of all boxes form a connected graph that avoids \(I_{\mathrm{per}}\). For \(L=kn\), \(k\ge3\), \eqref{eq:fischer} and translation invariance give
\begin{equation}\label{eq:periodic}
 \log\Pp_{G_L}(T\cap I=\emptyset)\ge k^{-d}\log\Pp_{G_L}(T\cap I_{\mathrm{per}}=\emptyset)=k^{-d}\log\frac{\tau(G_L\setminus I_{\mathrm{per}})}{\tau(G_L)} .
\end{equation}

\paragraph{The limit \(k\to\infty\).}
For a connected graph \(G\) on \(\Z^d\) with period \(n\) let \(\Delta_{G}(\vartheta)\) be its Laplacian on functions with \(f(x+n\gamma)=\vartheta^\gamma f(x)\) for \(\gamma\in\Z^d\), a matrix of size \(n^d\). By the matrix-tree theorem, \(L^d\,\tau(G/kn\Z^d)\) is the product of the nonzero eigenvalues of all \(\Delta_{G}(\vartheta)\) with \(\vartheta^k=1\).

We have \(\det\Delta_{G}(\vartheta)\ge c\,|\vartheta-1|^2\) with some \(c=c(G)>0\). Indeed a unit vector of energy \(\varepsilon\) is constant up to \(C\sqrt\varepsilon\) along paths of bounded length. Since \(G\) is connected, some of these paths join \(x\) to its translates by \(n\) in each coordinate direction, so \(|\vartheta-1|\le C'\sqrt\varepsilon\). The other eigenvalues are bounded below near \(\vartheta=1\) by continuity, and all are bounded below away from \(\vartheta=1\). So \(\log\det\Delta_{G}\) is bounded above, continuous away from \(\vartheta=1\), and at least \(2\log|\vartheta-1|-C\). In its Riemann sum over \(\vartheta^k=1\), \(\vartheta\ne1\), the points within \(\delta\) of \(1\) contribute at most \(C\delta^d(1+\log(1/\delta))\) in absolute value, uniformly in \(k\). So the sums converge to the integral. The nonzero eigenvalues of \(\Delta_{G}(1)\) do not depend on \(k\), and their contribution vanishes after taking logarithms and dividing by \(k^d\). Hence the right side of \eqref{eq:periodic} tends to
\[
 \int\log\frac{\det\Delta_H(\vartheta)}{\det\Delta_{\Z^d}(\vartheta)}\,d\vartheta=\int\log\det\bigl(\ang{\bar f,\bar f'}_\vartheta\bigr)_{f,f'\in I}\,d\vartheta ,
\]
where \(\bar f\in\M\) is the class of the edge \(f\). The equality is the identity \(\det(\Delta-\partial_I\partial_I^*)=\det\Delta\,\det(1-\partial_I^*\Delta^{-1}\partial_I)\), whose last matrix is \(1-Y_\vartheta\) restricted to \(I\), and the entries of \(1-Y_\vartheta\) are the inner products after projecting away from the stars.

The left side is finite, so the classes \(\bar f\), \(f\in I\), are linearly independent over \(\F_n\). Let \(U\) be their span, of dimension \(|I|\). By Lemma~\ref{lem:cov}(i) and Proposition~\ref{prop:slope} the integral is at least \(\lambda(U)\ge-\kappa_d|I|\).
\end{proof}

\begin{remark}
The constant \(\kappa_d\) in Proposition~\ref{prop:avoid} is the best possible. Let \(I\) consist of the edges of a large cube \(B\) outside one of its spanning trees and of all edges leaving \(B\) except one. As in Section~\ref{sec:trees}, the probability is at most \(1/\tau(B)=e^{-h_d|B|+o(|B|)}\), while \(|I|=(d-1)|B|+o(|B|)\). This does not show that the growth rate in Theorem~\ref{thm:cuts} is sharp, and in the plane it is not.
\end{remark}

\section{Infinite cuts}\label{sec:infinite}

\begin{theorem}\label{thm:infinite}
Let \(d\ge2\), \(c>0\), and let \(X\) be a random subset of \(\Z^d\). Suppose that for every finite set \(\mathcal L\) of oriented edges, on distinct underlying edges, the probability that all tails of \(\mathcal L\) lie in \(X\) and all heads lie outside \(X\) is at most \(e^{-(\kappa_d+c)|\mathcal L|}\). Then almost surely there is no infinite cut whose edges, all oriented from the same side to the other, have their tails in \(X\) and their heads outside \(X\).
\end{theorem}

By countable additivity it is enough to consider infinite cuts \(E\) through a fixed edge \(xy\) with \(x=0\), with sides \(A\ni x\) and \(A^c\ni y\). Both sides are infinite. Let \(\Lambda_n=[-n,n]^d\cap\Z^d\) and \(S_n=\Lambda_n\setminus\Lambda_{n-1}\), which induces a connected graph. Let \(m(n)\) be the number of edges of \(E\) with both ends in \(\Lambda_n\), and \(\ell(n)\) the number with both ends in \(S_n\).

For \(n\ge1\) both sides meet \(S_n\), so \(\ell(n)\ge1\) and \(n\le m(n)\le d(2n+1)^d\). There are infinitely many \(p\) with \(m(2p)\le2^{d+1}m(p)\), since otherwise \(m(2^i)\) would grow at least like \(2^{(d+1)i}\). For each such \(p\) some \(n\in(p,2p]\) has \(\ell(n)\le m(2p)/p\le2^{d+2}m(n)/n\). Call \(n\) \emph{good} if \(\ell(n)\le2^{d+2}m(n)/n\).

Every component of the graph induced on \(A\cap\Lambda_n\) meets \(S_n\), since \(A\) is connected and infinite. Every component of \(A\cap S_n\) is incident to an edge of \(E\) inside \(S_n\), and different components use different edges. The same holds for \(A^c\). So \(\Lambda_n\setminus E\) has at most \(2\ell(n)\) components.

\begin{lemma}\label{lem:tiles}
Let \(\mathcal A(n,m,\ell)\) be the set of functions \(a:\Lambda_n\to\{0,1\}\) with exactly \(m\) edges of \(\Lambda_n\) between different values, exactly \(\ell\ge1\) of them inside \(S_n\), and at most \(2\ell\) components of constant value. Then \(|\mathcal A(n,m,\ell)|\le e^{\kappa_dm+C\ell\log n}\) for \(n\ge2\), with \(C=C(d)\).
\end{lemma}

\begin{proof}
Call an edge \emph{bichromatic} if \(a\) takes different values at its ends. The restriction of \(a\) to \(S_n\) is determined, up to exchanging \(0\) and \(1\), by its \(\ell\) bichromatic edges. So there are at most \(2(C_1n^{d-1})^\ell\) restrictions. Fix one, let \(\mathcal N\) be the set of \(a\in\mathcal A(n,m,\ell)\) with this restriction, and suppose \(\mathcal N\ne\emptyset\). Put \(s=2n+1\).

Divide a box \(\hat\Lambda\) of side \(ks\) into \(k^d\) tiles \(u\in\{0,\dots,k-1\}^d\), each a copy of \(\Lambda_n\). For any choice of \(a_u\in\mathcal N\) place in the tile \(u\) the function \(a_u\) reflected in the coordinates \(i\) with \(u_i\) odd. The facing layers of adjacent tiles then carry mirror images of the same function. So the resulting function \(\hat a\) has no bichromatic edges between tiles, \(k^dm\) bichromatic edges in all, and at most \(2\ell k^d\) components of constant value.

View \(\hat\Lambda\) as a subset of \(G_L\) with \(L\) large. Let \(\hat E\) consist of the bichromatic edges of \(\hat a\) and of all \(2d(ks)^{d-1}\) edges leaving \(\hat\Lambda\). Then \(G_L\setminus\hat E\) has at most \(2\ell k^d+1\) components, one of them outside \(\hat\Lambda\). Let \(F\subset\hat E\) be a minimal set for which \((G_L\setminus\hat E)\cup F\) is connected, chosen in the same way for all \(L\). Then \(|F|\le2\ell k^d\). Put \(I=\hat E\setminus F\). Each edge of \(F\) is a bridge of \(G_L\setminus I\), so \(\{T\cap I=\emptyset\}=\{T\cap\hat E=F\}\). By Proposition~\ref{prop:avoid} the probability of this event has a limit as \(L\to\infty\), and the limit is at least \(e^{-\kappa_d(k^dm+2d(ks)^{d-1})}\).

For a given \(T\) we count the choices \((a_u)\) with \(T\cap\hat E=F\). The set \(F\subset T\) has at most \(r=2\ell k^d\) edges, each with an end in \(\hat\Lambda\), and there are at most \(M=2d(ks)^d\) such edges. The graph \(T\setminus F\) has \(|F|+1\) components, each outside \(\hat\Lambda\) or inside one component of constant value. So \(F\) and at most \(2^{|F|+1}\) choices of values determine \(\hat a\). Since \(\ell\) is at most the number of edges of \(\Lambda_n\), which is less than \(ds^d\), we have \(r\le M\). The number of choices is therefore at most \(2\cdot2^r(eM/r)^r\le2(2ed\,s^d)^r\). Sum the probabilities \(\Pp_{G_L}(T\cap\hat E=F)\) over all choices and let \(L\to\infty\) to get
\[
 |\mathcal N|^{k^d}e^{-\kappa_d(k^dm+2d(ks)^{d-1})}\le2(2ed\,s^d)^{2\ell k^d}.
\]
Take \(k^d\)th roots and let \(k\to\infty\). This gives \(|\mathcal N|\le e^{\kappa_dm}(2ed\,s^d)^{2\ell}\). Multiply by the number of restrictions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:infinite}]
Fix one of the two orientations. If a cut \(E\) as above exists, then for infinitely many good \(n\) the restriction of \(\1_A\) to \(\Lambda_n\) lies in \(\mathcal A(n,m,\ell)\) for some \(m\ge n\) and \(1\le\ell\le2^{d+2}m/n\), and its \(m\) bichromatic edges satisfy the condition on tails and heads. By Lemma~\ref{lem:tiles} the probability that this happens for some \(n\ge n_0\) is at most
\[
 \sum_{n\ge n_0}\sum_{m\ge n}\frac{2^{d+2}m}n\exp\Bigl(\kappa_dm+C2^{d+2}\frac{m\log n}n-(\kappa_d+c)m\Bigr)\le\sum_{n\ge n_0}\sum_{m\ge n}2^{d+2}m\,e^{-cm/2}
\]
for large \(n_0\). This tends to \(0\) as \(n_0\to\infty\).
\end{proof}

\section{The Potts model}\label{sec:potts}

We extend the argument of \cite[Section~5]{Pei} from three to \(d\) dimensions and use the new bounds on cuts. Let \(d\ge3\), \(\alpha=1-1/q\), \(K\ge e^{\kappa_d}\) and \(c>0\), and put
\[
 \beta_0=2\alpha(\log K+c),\quad B=K^2e^{2c},\quad x(q)=B^{1-1/q},\quad u(q)=1+\frac{x(q)-1}q,\quad y(q)=\frac{x(q)}{u(q)}.
\]
So \(x(q)=e^{\beta_0}\). For \(0<s<1\) let \(f(0)=\log\frac{1+s}{1-s}\) and \(f(k)=-\log(1-s^k)\) for \(1\le k\le d\).

\begin{proposition}\label{prop:criterion}
Let \(Q\ge3\) be an integer. Suppose there are \(s,\gamma\in(0,1)\), \(t,\rho>0\) and an integer \(m_0\) with
\begin{gather}
 t\ge\max_{0\le k<d}\frac{f(k)-f(d)}{d-k},\qquad Q>d(\log B+B-1),\label{eq:A1}\\
 s^2x(Q)\ge e^t,\qquad y(Q)\ge e^t,\qquad y(Q)^d<Q(1-s^d),\label{eq:A2}\\
 \rho>\frac1Q+\frac1{1000}\Bigl(1-\frac1Q\Bigr),\qquad4e\,e^{-(1-\gamma)cm_0}<1,\label{eq:H1}\\
 \rho\Bigl[1+\Bigl(1-\frac1d\Bigr)\Bigl(\frac{m_0}{2d}\Bigr)^{1/(d-1)}\Bigr]+\sum_{m\ge m_0}\Bigl(\frac m{2d}\Bigr)^{d/(d-1)}e^{-\gamma cm}<1.\label{eq:H2}
\end{gather}
Then the conclusions of Theorem~\ref{thm:potts} hold in dimension \(d\) for every integer \(q\ge Q\).
\end{proposition}

\begin{proof}
By \cite[Lemma~2.1]{Pei} it is enough to find \(C',c'>0\), depending on \(d,q\), with \(\phi^0_p(D_r)\le C'e^{-c'r}\) for all \(r\ge1\) and all \(\beta>0\) with \(\theta(p)\le10^{-3}\). Fix \(q\ge Q\). Conditions \eqref{eq:A2} hold with \(q\) in place of \(Q\). Indeed \(x\) and \(y\) increase, and
\[
 q^2\frac d{dq}\log y(q)=\Bigl(1-\frac{x}{qu}\Bigr)\log B+\frac{x-1}u\le\log B+B-1,
\]
so \(y(q)^d/q\) decreases for \(q\ge Q\) by \eqref{eq:A1}.

\paragraph{Couplings \(0<\beta\le\beta_0\).}
By monotonicity in \(p\) we may take \(\beta=\beta_0\). In a finite free box let \(A\ni0\) be a connected set of \(N\) sites with \(i\) internal edges and \(j\) edges to the rest of the box. Its edge boundary in \(\Z^d\) has size \(m=2dN-2i\ge j\). Let \(E_A\) be the event that \(A\) is exactly the component of color zero containing \(0\). All \(j\) edges join different colors on \(E_A\), so its weight is at most \(x^iZ_{\mathrm{out}}\), where \(Z_{\mathrm{out}}\) is the free partition function of the rest of the box.

To bound the full partition function below, give the sites of \(A\) independent uniform colors, sample the rest from the free model on its own, and expand the \(i+j\) remaining factors \(1+(x-1)\1_{\{\sigma_u=\sigma_v\}}\). Given the random-cluster configuration outside \(A\), the colors of the outside clusters and of the sites in \(A\) are independent and uniform. Any \(k\) requested equalities then have probability at least \(q^{-k}\). So the full partition function is at least \(q^NZ_{\mathrm{out}}u^{i+j}\), and
\[
 \Pp(E_A)\le q^{-N}y^iu^{-j}=\Bigl(\frac{y^d}q\Bigr)^Ny^{-m/2}u^{-j}.
\]

Compare this with independent bond percolation \(\Pp_s\) in which each edge is open with probability \(1-s\). Orient the internal edges of \(A\) toward increasing coordinate sum and let \(k(v)\) be the indegree of \(v\). With probability \(\prod_{k(v)>0}(1-s^{k(v)})\) every vertex with \(k(v)>0\) has an open incoming edge. On this event select one such edge uniformly at each of these vertices. The selected edges form a forest with one tree for each vertex of indegree \(0\). Given the selection and the states of all other edges, an unselected edge at a vertex with \(l\ge1\) other open incoming edges has odds \(\frac{1-s}s\cdot\frac l{l+1}\) of being open, since the selection contributes the reciprocal of the number of open edges. So its conditional probability of being open is at least \((1-s)/(1+s)\). Averaging over the other edges, this also holds when only some of their states are known. Given the forest, choose unselected edges that join its trees, fewer than the number of vertices of indegree \(0\), and expose them one after the other. This gives
\[
 \Pp_s(A\text{ is internally connected})\ge\exp\Bigl\{-\sum_{v\in A}f(k(v))\Bigr\}\ge(1-s^d)^Ne^{-mt/2},
\]
by \eqref{eq:A1} and \(\sum_v(d-k(v))=m/2\). Closing the \(j\) edges to the rest of the box costs \(s^j\), and then \(A\) is the open cluster \(\mathcal C(0)\) of \(0\) in the box. Since \(yu=x\),
\[
 \frac{\Pp(E_A)}{\Pp_s(\mathcal C(0)=A)}\le\Bigl(\frac{y^d}{q(1-s^d)}\Bigr)^N\Bigl(\frac{e^t}y\Bigr)^{(m-j)/2}\Bigl(\frac{e^t}{s^2xu}\Bigr)^{j/2}.
\]
The last two factors are at most \(1\) by \eqref{eq:A2} and \(u\ge1\). An open path from \(0\) to distance \(r\) lies in a component of one color with at least \(r+1\) sites. The events \(\{\mathcal C(0)=A\}\) are disjoint, so summing over \(A\) and over the colors, and letting the box grow, gives
\[
 \phi^0_p(D_r)\le q\Bigl(\frac{y^d}{q(1-s^d)}\Bigr)^{r+1}\qquad(0<\beta\le\beta_0).
\]

\paragraph{Couplings \(\beta\ge\beta_0\): no infinite component.}
Let \(\theta(p)\le10^{-3}\). Take a subsequential local limit of the joint laws of spins and bonds on even tori, let \(X\) be the set of sites of color zero in this limit, and call an oriented edge \emph{compatible} if its tail is in \(X\) and its head is not. A given set of \(m\) oriented edges on distinct underlying edges is compatible with probability at most
\begin{equation}\label{eq:cost}
 e^{-\beta m/(2\alpha)}\le K^{-m}e^{-cm}.
\end{equation}
This is proved in \cite[Section~5.2]{Pei} for \(d=3\), and the proof is the same in every dimension. On a large even torus write \(\1_X\) for the indicator of its sites of color zero, \(\mathbb E\) for the expectation and \(P\) for the transition matrix of the simple random walk. Gaussian domination \cite[Section~2.1]{Pei} says that
\[
 \mathbb E\exp\ang{g,\1_X-1/q}\le\exp\Bigl\{\frac{\alpha}{4d\beta}\ang{g,(I-P)^{-1}g}\Bigr\}
\]
for every \(g\) with sum zero, with the inverse taken on functions of mean zero. Let \(\eta=\sum(\delta_v-\delta_w)\), summed over the given oriented edges \(vw\). By Cauchy--Schwarz \(\ang{\eta,F}^2\le2dm\ang{F,(I-P)F}\) for every \(F\), so \(\ang{\eta,(I-P)^{-1}\eta}\le2dm\). With \(g=\beta\eta/\alpha\) the right side is at most \(e^{\beta m/(2\alpha)}\), while \(\ang{g,\1_X}=\beta m/\alpha\) if all edges are compatible. By Markov's inequality \eqref{eq:cost} holds on every large even torus. The event depends on finitely many spins, so the bound passes to the limit.

By \eqref{eq:cost} and Theorem~\ref{thm:infinite}, almost surely no infinite cut is compatible. By Theorem~\ref{thm:cuts}, at most \(K^m/d\) finite cuts of size \(m\) contain a given edge. Suppose that \(X\) has an infinite component \(\mathcal U\). A \emph{hole} is a component \(\mathcal H\) of \(\Z^d\setminus\mathcal U\). The edges between \(\mathcal U\) and \(\mathcal H\) form a cut, since every other hole touches \(\mathcal U\), and it is compatible when oriented into \(\mathcal H\). So it is finite, and since \(\Z^d\) minus a finite set of edges has only one infinite component and \(\mathcal U\) is infinite, \(\mathcal H\) is finite. We show that \(\mathcal U\) and its holes cannot cover the cube \(\Lambda_L=[-L,L]^d\cap\Z^d\).

With probability tending to one as \(L\to\infty\), at most \(\rho|\Lambda_L|\) sites of \(\Lambda_L\) lie in \(X\). This follows from \eqref{eq:H1}, since the mean density is at most \(1/q+\alpha\theta(p)<\rho\) and the Gaussian bound of \cite[Section~5.3]{Pei} for constant fields on \(\Lambda_L\) holds in every dimension \(d\ge3\). A finite set of \(v\) sites with \(m\) boundary edges satisfies
\begin{equation}\label{eq:iso}
 v\le\Bigl(\frac m{2d}\Bigr)^{d/(d-1)}\le m^2,
\end{equation}
by the Loomis--Whitney inequality, because each point of a coordinate projection accounts for two boundary edges.

\emph{Small holes.} A hole with \(m<m_0\) boundary edges that meets \(\Lambda_L\) has its boundary in \(\Lambda'=\Lambda_{L+m_0^2+2}\), and by \eqref{eq:iso} its volume is at most \(\frac m{2d}\bigl(\frac{m_0}{2d}\bigr)^{1/(d-1)}\). Every component of \(\mathcal U\cap \Lambda'\) meets the inner vertex boundary \(\partial \Lambda'\), so \(\mathcal U\cap \Lambda'\) has at least \(|\mathcal U\cap \Lambda'|-|\partial \Lambda'|\) internal edges. At most \((2d-2)|\mathcal U\cap \Lambda'|+2|\partial \Lambda'|\) edges remain for the disjoint boundaries of the holes. By the density bound for \(\Lambda'\), with probability tending to one \(|\mathcal U\cap\Lambda'|\le\rho|\Lambda'|\) for every possible \(\mathcal U\). Since \(|\Lambda'|/|\Lambda_L|\to1\) and \(|\partial\Lambda'|=o(|\Lambda_L|)\), the volume of these holes together with \(|\mathcal U\cap\Lambda_L|\) is then at most \(|\Lambda_L|\) times the first term of \eqref{eq:H2} plus \(o(|\Lambda_L|)\).

\emph{Large holes.} For \(m\ge m_0\) let \(k=\lceil|\Lambda_L|e^{-\gamma cm}\rceil\). Suppose some \(\mathcal U\) has \(k\) holes with \(m\) boundary edges, each with a boundary edge incident to \(\Lambda_L\). Choose one oriented boundary edge incident to \(\Lambda_L\) for each of them. There are at most \(4d|\Lambda_L|\) oriented edges to choose from, and the cuts of different holes are disjoint. By \eqref{eq:cost} applied to their union, this has probability at most
\[
 \binom{4d|\Lambda_L|}k\Bigl(\frac{K^m}d\Bigr)^kK^{-mk}e^{-cmk}\le\bigl[4e\,e^{-(1-\gamma)cm}\bigr]^k .
\]
The base is below \(1\) by \eqref{eq:H1} and summable in \(m\), and \(k\to\infty\) as \(L\to\infty\) for each \(m\). By dominated convergence, with probability tending to one there are fewer than \(|\Lambda_L|e^{-\gamma cm}\) such holes for every \(m\ge m_0\) and every \(\mathcal U\). By \eqref{eq:iso} their total volume is at most \(|\Lambda_L|\) times the sum in \eqref{eq:H2}.

\emph{Holes containing \(\Lambda_L\).} A hole that meets \(\Lambda_L\) and has no boundary edge incident to \(\Lambda_L\) contains \(\Lambda_L\). By \eqref{eq:iso} it has \(m\ge|\Lambda_L|^{1/2}\) boundary edges and one of them lies on the positive first coordinate axis within distance \(m^2+1\) of \(0\). The probability of this is at most \(\sum_{m\ge|\Lambda_L|^{1/2}}2(m^2+1)e^{-cm}=o(1)\).

By \eqref{eq:H2} the set \(\mathcal U\) and its holes cover fewer than \(|\Lambda_L|\) sites of \(\Lambda_L\) with probability tending to one. So almost surely \(X\) has no infinite component.

\paragraph{Couplings \(\beta\ge\beta_0\): decay.}
Let \(\theta(p)\le10^{-3}\) and suppose that the component of \(X\) containing \(0\) reaches graph distance \(r\). It is finite. Fill the finite components of its complement. The result is a finite connected set with connected complement, whose cut is compatible when oriented outward. The component spans at least \(r/d\) in some coordinate, and each intermediate value of that coordinate accounts for two boundary edges of the filled set in a fixed transverse direction. So the cut has \(m\ge2r/d\) edges, and as before one of them lies on the positive first coordinate axis within distance \(m^2+1\) of \(0\). An open path lies in a component of one color, and the free measure is dominated by the torus limit for the increasing event \(D_r\). Hence
\[
 \phi^0_p(D_r)\le q\sum_{m\ge2r/d}2(m^2+1)e^{-cm}\qquad(\beta\ge\beta_0,\ \theta(p)\le10^{-3}).
\]
With the bound for \(\beta\le\beta_0\) this proves the required estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:potts}]
We apply Proposition~\ref{prop:criterion} with \(\gamma=3/4\) and the values
\[
\begin{array}{c|ccccccc}
 d&Q&K&s&t&c&m_0&\rho\\ \hline
 3&157&2.308755&.5139&.33008&.0002&225000&.0075\\
 4&222&1.947546&.6026&.31328&.00015&300000&.006
\end{array}
\]
We have \(K\ge e^{\kappa_d}\) by the expansion \(h_d=\log2d-\sum_{k\ge1}p_{2k}/(2k)\), where \(p_{2k}\) is the return probability of the simple random walk after \(2k\) steps. Truncating the sum at \(k=200\) gives \(e^{\kappa_3}<2.3087549\) and \(e^{\kappa_4}<1.9475451\). The conditions with the least room are, with bounds rounded in the safe direction,
\[
\begin{array}{c|cc|cc|cc}
 d&e^t<&s^2x(Q)>&y(Q)^d<&Q(1-s^d)>&\text{left of \eqref{eq:H2}}<&1/Q+(1-1/Q)/1000<\\ \hline
 3&1.39108&1.39333&135.49&135.69&.9759&.00737\\
 4&1.36791&1.36947&192.51&192.72&.1567&.00551
\end{array}
\]
The maximum in \eqref{eq:A1} is attained at \(k=0\) and is less than \(.33006\) and \(.31326\), respectively. Further \(d(\log B+B-1)<19\) and \(y(Q)>3.7\) in both cases, and the second expression in \eqref{eq:H1} is \(4e\,e^{-11.25}<.0002\). A short program verifies all these inequalities in interval arithmetic, see the note on data below.
\end{proof}

\section*{Data}
The program and its output are at \href{https://github.com/PeaBrane/peabrane.github.io/tree/\pin/files/cut-count-checks}{github.com/PeaBrane/peabrane.github.io}, in the directory \texttt{files/cut-count-checks} at commit \texttt{\pinshort}.

\section*{AI assistance}
AI tools were used to develop the proofs, write the arithmetic checker, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}